\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\Ext}{Ext}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Nzero}{\mathbb Z_{\ge 0}}

\title{Exact Tur\'an results for star forests joined to\\ multipartite graphs \thanks{The work is supported by NSFC(11871015) and CGLSTDFFJ(2023L3003). E-mail: 1519036064@qq.com (L. Zhang), qliu@fzu.edu.cn (Q. Liu),  yhong@fzu.edu.cn (Y. Hong)
}}
\author{Liping Zhang$^{a}$, Qinghai Liu$^{a,c}$\footnote{Corresponding author.},  Yanmei Hong$^{b,c}$
	\\[1mm]
	{\small \it
		$^a$Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian, 350108 China}\\
	{\small \it
		$^b$School of Mathematics and Statistics, Fuzhou University, Fuzhou, Fujian, 350108 China}\\
	{\small \it
		$^c$Key Laboratory for Operations Research and Cybernetics of Fujian Universities}
}
\date{}

\begin{document}
	\maketitle
	
	\begin{abstract}
		Simonovits's theorem on color-$a$-critical graphs determines the
		extremal graphs for joins of a matching with sufficiently large
		complete multipartite graphs. We extend this matching case to
		star forests.
		Let $S$ be the disjoint union of $a$ stars with
		$1\le \ell_1\le\cdots\le\ell_a$ leaves, respectively, and let
		$F=S\vee K(m_1,\ldots,m_{d-1})$, where $d\ge2$.
		Suppose that $m_j\ge a+d(\ell_a-1)$ for every $j$, and that
		the numbers $\lambda_i=(a-i)/d+(\ell_i-1)/2$ have a unique
		maximum at $i=i_*$.
		We determine the exact Tur\'an number of $F$ and characterize
		all extremal graphs for sufficiently large $n$.

		The same extremal family is obtained when the multipartite factor
		is replaced by any fixed $(d-1)$-colourable graph containing a
		complete $(d-1)$-partite graph with $M=a+d(\ell_a-1)$ vertices in each part.
		In particular, the bound $m_j\ge M$ is a sufficient condition for the stated result for complete multipartite factors. We do not
		claim it is optimal. However, these
		sizes cannot simply be replaced by $m_j\ge v(S)$ while retaining
		the same conclusion.
		
	\end{abstract}

	\noindent\textbf{Keywords:} Tur\'an number; star forest; extremal graph;
	stability.
	\par\noindent\textbf{Mathematics Subject Classification (2020):} 05C35.
	
	\section{Introduction}
	
	Given a graph $F$, a graph $G$ is called \textit{$F$-free} if $G$ does not contain a copy of $F$ as a subgraph. Denote by $\operatorname{ex}(n, F)$ the maximum number of edges in an $F$-free graph on $n$ vertices, and by $\Ext(n,F)$  the family of extremal graphs,
	with graphs identified up to isomorphism. An $n$-vertex $F$-free graph with $\operatorname{ex}(n,F)$ edges is called \emph{extremal for $F$}. A classical extremal problem is to determine the value of $\operatorname{ex}(n, F)$. The question for $F = K_3$ was first answered by Mantel \cite{Mantel} in 1907.

	In 1941, Tur\'{a}n \cite{Turan1}  proved that $\operatorname{ex}(n, K_{d+1}) = t_d(n) = \left(1 - \frac{1}{d}\right)\binom{n}{2} + o(n^2)$, and showed that  $T_d(n)$ is the unique extremal graph for $K_{d+1}$. Here $T_d(n)$ is the complete $d$-partite graph on $n$ vertices with part sizes as equal as possible, i.e., each part contains either $\lfloor n/d \rfloor$ or $\lceil n/d \rceil$ vertices. Write $t_d(n)=e(T_d(n))$.

	In 1966, Erd\H{o}s and Simonovits \cite{Simonovits2} gave a general result for $\operatorname{ex}(n, F)$. Let $G$ be a graph. The chromatic number of $G$, denoted by $\chi(G)$, is the minimum number $k$ such that there exists a map $\phi: V(G) \to \{1, \ldots, k\}$ with $\phi(u) \neq \phi(v)$ for every edge $uv \in E(G)$.
	\begin{theorem}[Erd\H{o}s-Simonovits-Stone Theorem \cite{Simonovits2}]\label{thm-ESS}
		For every graph $F$ with $\chi(F) = d+1$, if $n$ is sufficiently large, then
		$$\operatorname{ex}(n, F) = \left(1 - \frac{1}{d} + o(1)\right)\binom{n}{2}.$$
	\end{theorem}
	Thus, for non-bipartite forbidden graphs, the chromatic number determines
	the quadratic term of $\operatorname{ex}(n, F)$. 
	The stability theorem
	of Erd\H{o}s and Simonovits further implies that every extremal graph
	can be changed into $T_d(n)$ by modifying $o(n^2)$ edges; see
	\cite{Simonovits3,Furedi}. Determining the linear term and the exact
	extremal graphs requires more information about $F$.
	
	\noindent\textbf{Notation:} Let $S$ be a set; denote by $|S|$ its cardinality. For a graph $G$, let $V(G)$ and $E(G)$ denote its vertex set and edge set, respectively. Moreover, let $v(G) = |V(G)|$ and $e(G) = |E(G)|$. For each $v \in V(G)$, denote by $d_G(v)$ the degree of $v$ in $G$. If $V' \subseteq V(G)$, then $G[V']$ denotes the subgraph of $G$ induced by $V'$. Given two vertex-disjoint graphs $G_1$ and $G_2$, let $G_1 \bigsqcup G_2$ denote the disjoint union with vertex set $V(G_1) \cup V(G_2)$ and edge set $E(G_1) \cup E(G_2)$. Let $G_1 - G_2$ denote the spanning subgraph of $G_1$ with edge set $E(G_1) \setminus E(G_2)$, and let $G_1 \setminus G_2$ denote the induced subgraph of $G_1$ on vertex set $V(G_1) \setminus V(G_2)$. If $G_1$ and $G_2$ are vertex-disjoint, then denote by $G_1 \vee G_2$ the graph obtained by joining every vertex of $G_1$ to every vertex of $G_2$. Let $K(m_1, \ldots, m_d)$ denote the complete $d$-partite graph with part sizes $m_1, \ldots, m_d$ respectively. If $m_1 = \cdots = m_d$, we simply denote $K(m_1, \ldots, m_d)$ by $K_d(m_1)$. Let $S_{l+1}=K_{1,l}$ denote the star with $l$
	leaves.
	
	A graph $F$ is called \textit{color-$a$-critical} if there exists a set $A$ of $a$ edges such that $\chi(F - A) < \chi(F)$, and for any vertex set $B$ with $|B| = a-1$, we have $\chi(F - B) = \chi(F)$. Color-$1$-critical graphs are usually called simply color-critical. In 1968, Simonovits \cite{Simonovits3} proved that if $F$ is a color-critical graph with $\chi(F) = d+1$, then there exists an integer $n_0$ such that for all $n > n_0$, the Tur\'{a}n graph $T_d(n)$ is the unique $n$-vertex extremal graph for $F$. In 1974, Simonovits \cite{Simonovits4} gave a more general result covering the cases $a > 1$.
	
	\begin{theorem}[Simonovits \cite{Simonovits4}]\label{thm-S}
		If $F$ is a color-$a$-critical graph with $\chi(F) = d+1$, then there exists an integer $n_0$ such that for all $n > n_0$, the graph $H(n,a,d) = K_{a-1} \vee T_d(n-a+1)$ is the unique $n$-vertex extremal graph for $F$.
	\end{theorem}
	
	Graphs of the form $H(n,a,d)$ also occur as unique extremal graphs in other results of Simonovits. For instance, $H(n,6,2)$ is the unique extremal graph for the dodecahedron graph $D^{20}$, and $H(n,3,3)$ is the unique extremal graph for the icosahedron graph $I^{12}$, for all sufficiently large $n$; see~\cite[Theorems~2.4--2.5]{Simonovits4}. For each fixed $t\ge5$, Ma and Yuan~\cite[Lemma~5.3]{Ma} proved that the Kneser graph $K(t,2)$ is color-$3$-critical and has chromatic number $t-2$. Thus Theorem~\ref{thm-S} gives $H(n,3,t-3)=K_2\vee T_{t-3}(n-2)$ as its unique extremal graph for all sufficiently large $n$. Here $K(t,2)$ has the $2$-element subsets of $[t]$ as vertices, with two vertices adjacent exactly when the corresponding subsets are disjoint.
	
	Given a graph $F$, the \textit{blow-up} of $F$, denoted $F^{r+1}$, is the graph obtained by replacing each edge of $F$ with a clique $K_{r+1}$, using $r-1$ new vertices for each edge; these new vertices are distinct for different edges and do not belong to $F$. Let $P_{k+1}$ and $C_k$ denote the path and cycle of length $k$, respectively. Building on the work of Simonovits \cite{Simonovits4}, Glebov \cite{l7} proved in 2011 that for $r\ge2$ and all sufficiently large $n$, $H(n, \lfloor \frac{k-1}{2} \rfloor + 1, r)$ is the unique extremal graph for $P_{k+1}^{r+1}$ when $k$ is odd. When $k$ is even, the extremal graphs are obtained from the same graph $H(n, \lfloor \frac{k-1}{2} \rfloor + 1, r)$ by adding one edge inside a class of its Tur\'an part. In 2013, Liu \cite{Liu} proved that $H(n, \lfloor \frac{k-1}{2} \rfloor + 1, r)$ is the unique extremal graph for $C_k^{r+1}$ when $k$ is odd, $r\ge2$, and $(k,r)\ne(3,2)$, for all sufficiently large $n$. At the same time, he also proved that if $T$ is a tree with bipartition $(A, B)$ satisfying $|A| \le |B|$, and if $T$ has a leaf in $A$ and the independence number $\alpha(T) = |B|$, then for $d\ge3$ and all sufficiently large $n$, $H(n, |A|, d)$ is the unique extremal graph for $T^{d+1}$. 
	
	Kang, Zhu and Shan~\cite{Kang} studied the problem of forbidding
	blow-ups of a star and a path simultaneously, and determined the
	extremal number and extremal graphs for sufficiently large orders.
	Their forbidden graphs are formed by replacing individual edges with
	cliques. In the present problem, a common complete multipartite factor
	is joined to every vertex of a star forest. This gives a different
	class of forbidden graphs, for which we determine the full extremal
	family under the hypotheses below.
	
	The closest antecedent is the star-forest theorem of
	Lidick\'y, Liu and Palmer~\cite[Theorem~3]{LLP}.
	For $S=\bigsqcup_{j=1}^a S_{l_j+1}$ with $1\le l_1\le\cdots\le l_a$,
	they proved that, for all sufficiently large $n$,
	\[
	\ex(n,S)=\max_{i\in[a]}\left\{
	\binom{a-i}{2}+(a-i)(n-a+i)
	+\left\lfloor\frac{(l_i-1)(n-a+i)}{2}\right\rfloor
	\right\}.
	\]
	Their extremal constructions have a universal clique of order $a-i$
	joined to a graph with the maximum number of edges subject to
	maximum degree at most $l_i-1$.
	We study the corresponding non-bipartite problem obtained by joining
	a star forest to a sufficiently large complete multipartite graph.
	Before introducing the main results, we need the following definition.

	For $b,s\in\Nzero$, define
	$
	\phi_b(s)=\max\{e(J): |V(J)|=s, \Delta(J)\le b\}.
	$
	In particular, $\phi_b(0)=0$. %
	Fix $r,b\in\Nzero$ and an integer $n\ge r$. For
	$\boldsymbol n=(n_1,\ldots,n_d)\in\Nzero^d$ with
	$\sum_{p\in [d]} n_p=n-r$, let
	\begin{equation}\label{eq:psi}
	\Psi_b(\boldsymbol n)=
	\sum_{1\le p<q\le d}n_pn_q+\sum_{p=1}^d\phi_b(n_p),
	\end{equation}
	and let $\Bcal(n-r,b,d)$ be the set of tuples maximizing this expression.
	
	\begin{definition}\label{def:canonical}
		The family $\Hcal^*(n,r,b,d)$ consists of all graphs $H$ admitting
		a partition
		$V(H)=C\sqcup V_1\sqcup\cdots\sqcup V_d$
		such that:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $|C|=r$ and $(|V_1|,\ldots,|V_d|)\in\Bcal(n-r,b,d)$;
			\item $H[C]$ is a complete graph and every vertex of $C$ is adjacent to every
			vertex of $V(H)\setminus C$;
			\item for every \(1\le p<q\le d\), all edges between \(V_p\) and \(V_q\) are present;
			\item $\Delta(H[V_p])\le b$ and
			$e(H[V_p])=\phi_b(|V_p|)$ for every $p\in[d]$.
		\end{enumerate}
		We call $C$ the \emph{core} and the sets $V_p$ the \emph{principal
			classes}. The core is allowed to be empty.
	\end{definition}
	All graphs in this family have the same number of edges, namely
	\begin{equation}\label{eq:Egeneral}
	E(n,r,b,d)=\binom r2+r(n-r)
	+\max_{\substack{\boldsymbol n\in\Nzero^d\\\sum_p n_p=n-r}}
	\Psi_b(\boldsymbol n)
	=t_d(n)+
	\left(\frac{r}{d}+\frac{b}{2}\right)n+O_{r,b,d}(1).
	\end{equation}
	This formulation includes the parity restrictions on bounded-degree
	graphs and does not presuppose that every optimal tuple of class
	sizes is balanced.
	For example, let $d=2$, $b=1$, and $n-r=2s$, where
	$s\ge3$ is odd. Since $\phi_1(t)=\lfloor t/2\rfloor$, both $(s,s)$
	and $(s-1,s+1)$ give $\Psi_1=s^2+s-1$.
	For any unbalanced tuple with sum $2s$, the cross-edge contribution
	is at most $s^2-1$ and the internal contribution is at most $s$.
	Hence both tuples maximize~\eqref{eq:psi}, although the two entries
	of the second tuple differ by two.
	For $i\in[a]$, define
	\begin{equation}\label{eq:lambdas}
	E_i(n)=E(n,a-i,l_i-1,d), \qquad\lambda_i=\frac{a-i}{d}+\frac{l_i-1}{2}.
	\end{equation}
	
	In the star-forest problem, the coefficient of $n$ in
	the $i$th construction is $(a-i)+(l_i-1)/2$.
	Here the correction to $t_d(n)$ has coefficient
	$\lambda_i=(a-i)/d+(l_i-1)/2$.
	The constructions have $d$ mutually complete principal classes
	in place of a single bounded-degree graph.
	The main structural step is to show that the neighbourhood profiles
	in all these classes determine one common core.
	This yields the full extremal family under the following hypotheses.
	
	\begin{theorem}\label{thm:main}
		Let  $a\ge 1,d\ge2, l_1\leq \cdots\leq l_{a}$ be positive integers. Let	
		$F_0=\bigsqcup_{j=1}^a S_{l_j+1}$, and let  $F=F_0 \vee K(m_1,\cdots,m_{d-1})$.	 	Suppose that
		$
		m_j\ge a+d(l_a-1)$ for all $1\le j\le d-1$ and that there is an index $i_*\in[a]$ satisfying
		$
		\lambda_{i_*} > \lambda_{i'}$  for all   $i'\in[a]\setminus\{i_*\}$.
		Then for all sufficiently large $n$,
		$
		\Ext(n,F)=\Hcal^*(n,a-i_*,l_{i_*}-1,d)$ and
		$\ex(n,F)=E_{i_*}(n)$.
	\end{theorem}

	When $l_1=\cdots=l_a=1$, the forest $F_0$ is a matching
	of size $a$, and $\lambda_i=(a-i)/d$ has its unique maximum at $i=1$.
	Theorem~\ref{thm:main} then gives the unique extremal graph
	$K_{a-1}\vee T_d(n-a+1)$.
	This is the matching case of Theorem~\ref{thm-S}:
	since $m_j\ge a$, deleting any $a-1$ vertices of $F$ leaves a matching
	edge and a vertex in every multipartite class, so the chromatic
	number remains $d+1$; deleting the $a$ matching edges reduces it to $d$.
	
	The complete multipartite factor can also be replaced by a graph
	that contains a sufficiently large complete multipartite subgraph.
	For an integer $s\ge1$, write $K_{d-1}(s)$ for the complete
	$(d-1)$-partite graph with $s$ vertices in each part; in particular,
	$K_1(s)$ is an independent set of order $s$.
	
	\begin{corollary}
		\label{cor:large-multipartite-factor}
		Let  $a\ge 1,d\ge2, l_1\leq \cdots\leq l_{a}$ be positive integers, and let	
		$F_0=\bigsqcup_{i\in[a]}S_{l_i+1}$.
		Suppose that there is an index $i_*\in[a]$ satisfying
		$
		\lambda_{i_*} > \lambda_{i'}$  for all   $i'\in[a]\setminus\{i_*\}$. Let $M=a+d(l_a-1)$, and let $Q$ be a fixed $(d-1)$-colourable graph containing
		$K_{d-1}(M)$ as a subgraph. Then for all sufficiently large $n$,
		\[
		\Ext(n,F_0\vee Q)=\Hcal^*(n,a-i_*,l_{i_*}-1,d),
		\qquad \ex(n,F_0\vee Q)=E_{i_*}(n).
		\]
	\end{corollary}
	
	The bound $m_i\ge a+d(l_a-1)$ is a sufficient condition for  Theorem~\ref{thm:main}. We do not
	claim it is optimal. However, Proposition \ref{prop:smallparts} gives that a condition on the multipartite part
	sizes cannot simply be replaced by $m_j\ge v(F_0)$ while retaining
	the same conclusion.
	The unique-maximizer assumption selects one asymptotic
	structure through the strict gap between the coefficients $\lambda_i$.
	The case in which two or more coefficients attain the maximum is
	not covered by Theorem~\ref{thm:main}.

	The proof starts from classical stability and treats every extremal
	graph. The structural theorem in~\cite[Theorem~1.a]{Simonovits4}
	guarantees a symmetric extremal graph under its path-embedding
	hypothesis. Its direct conclusion is an existence statement.
	Our argument instead identifies the full extremal family through
	neighbourhoods in a bounded exceptional set.
	
	Section~\ref{sec:constructions} gives the extremal constructions and the lower bound.
	The proof has three structural steps. First, in Section~\ref{subsec:exceptional}, stability and a
	minimum-degree estimate yield a bounded exceptional set $W$ such that
	the remaining principal classes have bounded internal maximum degree.
	We also obtain a uniform $o(n)$ bound on the number of missing
	cross-neighbours of each remaining vertex. Second, in Section~\ref{subsec:profiles}, we group vertices
	according to their exact neighbourhoods in $W$. Intersections of
	these neighbourhoods count possible star centres, and give the
	linear upper bound in~\eqref{eq:linearbound}. Third, in Section~\ref{subsec:fixed-core}, equality identifies
	a fixed core of size $a-i_*$ and forces internal maximum degree at
	most $l_{i_*}-1$. An exact edge count then gives the entire extremal
	family. %
	
	We write $v(J)=|V(J)|$, $e(J)=|E(J)|$, and
	$d_G(v,A)=|N_G(v)\cap A|$. For disjoint vertex sets $A,B$, let $e_G(A,B)$ denote the number of edges between them. For $X\subseteq V(J)$, the graph $J-X$
	is obtained by deleting $X$. A set is \emph{complete to} another set
	if every pair with one endpoint in each set is an edge. Let
	$f=v(F)$ and $L=l_a-1$, and let
	$ F_s=\bigsqcup_{j=1}^s S_{l_j+1}$ for $1\le s\le a$.
	When no stars remain to be selected, the corresponding selection
	step is omitted.  All parameters defining $F$ are fixed, while
	$n$ tends to infinity. Constants implicit in $O_F(\cdot)$ depend
	only on these fixed parameters. The notation $o(n)$ is uniform over
	vertices whenever a maximum over vertices is displayed.
	
	\section{Extremal constructions and the lower bound}\label{sec:constructions}
	
	\begin{lemma}\label{lem:degreecapacity}
		If $b\ge0$ and $s\ge b+1$, then $\phi_b(s)=\lfloor bs/2\rfloor$.
		For fixed $r,b,d$,
		\begin{equation}\label{eq:Easymptotic}
		E(n,r,b,d)=t_d(n)+\left(\frac rd+\frac b2\right)n+O_{r,b,d}(1).
		\end{equation}
	\end{lemma}
	\begin{proof}
		The degree-sum formula gives $e(J)\le\lfloor bs/2\rfloor$ whenever
		$\Delta(J)\le b$. We describe graphs attaining this bound.
		Label the vertices by the residues modulo $s$.
		If $b$ is even, join each vertex to the vertices at cyclic distances
		$1,\ldots,b/2$. This gives a $b$-regular graph. The case $b=0$ gives
		the empty graph. If $b$ is odd and $s$ is even, start with the
		$(b-1)$-regular graph formed by cyclic distances
		$1,\ldots,(b-1)/2$, and add the perfect matching
		joining opposite vertices.
		
		It remains to consider odd $b$ and odd $s$. Here $s\ge b+2$.
		Start with the $(b-1)$-regular graph formed by cyclic distances
		$1,\ldots,(b-1)/2$.  The edges joining $x$ to $x+(s-1)/2$
		form a Hamilton cycle,  and none of them is an
		edge already used. Add a matching of size $(s-1)/2$ from this cycle.
		All but one vertex now have degree $b$, and the remaining vertex has
		degree $b-1$. The number of edges is $\lfloor bs/2\rfloor$.
		
		For the second assertion, put $N=n-r$. Every tuple in~\eqref{eq:psi}
		satisfies
		$
		\Psi_b(\boldsymbol n)\le t_d(n-r)+\frac b2(n-r).
		$
		Taking a balanced tuple and using the first assertion, for large $n$, $ \max\Psi_b=t_d(n-r)+\frac b2(n-r)+O_{b,d}(1).$
		Finally,
		$t_d(n-r)=t_d(n)-(d-1)rn/d+O_{r,d}(1)$.
		Substituting into~\eqref{eq:Egeneral} proves~\eqref{eq:Easymptotic}.
	\end{proof}
	
	\begin{lemma}\label{lem:deletion}
		For $i\in[a]$ and $X\subseteq V(F_0)$ with $|X|\le a-i$, $ \Delta(F_0-X)\ge l_i.$
	\end{lemma}
	\begin{proof}
		Among the $a-i+1$ pairwise disjoint stars with indices
		$i,i+1,\ldots,a$, at least one avoids $X$. Its centre has at least
		$l_i$ neighbours in $F_0-X$.
	\end{proof}
	
	\begin{lemma}\label{lem:forestbound}
		Let $s\in[a]$. If a graph $J$ is $F_s$-free and $\Delta(J)\le L$, then $e(J)\le\frac{l_s-1}{2}v(J)+O_F(1).$
	\end{lemma}
	\begin{proof}
		Take a maximal collection of vertex-disjoint copies of $S_{l_s+1}$
		in $J$. There are at most $s-1$ copies: from $s$ such copies one could
		obtain $F_s$ by deleting surplus leaves. Let $X$ be the union of their
		vertex sets. Then $|X|\le(s-1)(l_s+1)$, and maximality gives
		$\Delta(J-X)\le l_s-1$. At most $L|X|=O_F(1)$ edges are incident
		with $X$. Therefore
		\[
		e(J)\le e(J-X)+L|X|
		\le \frac{l_s-1}{2}v(J-X)+O_F(1)
		\le \frac{l_s-1}{2}v(J)+O_F(1).
		\]
	\end{proof}
	
	\begin{lemma}\label{lem:localization}
		Let  $a\ge 1,d\ge2, l_1\leq \cdots\leq l_{a}$ be positive integers, and let	
		$F_0=\bigsqcup_{i\in[a]}S_{l_i+1}$. Suppose that
		$
		m_j\ge a+d(l_a-1)$ for all $1\le j\le d-1$. 	Fix $i\in[a]$, and suppose that a graph
		$H$ has a partition $C\sqcup V_1\sqcup\cdots\sqcup V_d$ with
		$|C|=a-i$ and $\Delta(H[V_p])\le l_i-1$ for every $p\in[d]$.
		Then $H$ is $F$-free.
	\end{lemma}
	\begin{proof}
		Suppose that a copy of $F$ exists, and denote its
		complete multipartite  vertex classes by $Q_1,\ldots,Q_{d-1}$. For every $j\in[d-1]$,
		\[
		|Q_j\setminus C|\ge m_j-(a-i)\ge dL+i>dL.
		\]
		Thus some principal class $V_{p(j)}$ contains at least $L+1$ vertices
		of $Q_j$. These indices are distinct. Indeed, if $p(j)=p(k)$ for
		$j\ne k$, a vertex of $Q_j\cap V_{p(j)}$ has at least $L+1$
		neighbours in $Q_k\cap V_{p(j)}$, exceeding the internal degree bound.
		
		A vertex of the $F_0$-copy outside $C$ cannot lie in any
		$V_{p(j)}$, for it too must be adjacent to all $L+1$ selected vertices
		of $Q_j$. There is exactly one principal class left. Let $X$ be the
		vertices of $F_0$ mapped into $C$. Then $|X|\le a-i$, and
		Lemma~\ref{lem:deletion} shows that $F_0-X$ has maximum degree at
		least $l_i$. Since this graph is mapped into a single principal class,
		we obtain a contradiction.
	\end{proof}
	
	Lemmas~\ref{lem:localization} and~\ref{lem:degreecapacity} give the following result.
	\begin{corollary}\label{cor:lower}
		Let  $a\ge 1,d\ge2$ be positive integers. Let	
		$F_0=\bigsqcup_{j=1}^a S_{l_j+1}$, and let  $F=F_0 \vee K(m_1,\cdots,m_{d-1})$.	 Suppose that
		$
		m_j\ge a+d(l_a-1)$ for all $1\le j\le d-1$. Then every graph in
		$\Hcal^*(n,a-i,l_i-1,d)$ is $F$-free for every $i\in[a]$. In particular,
		\begin{equation}\label{eq:lower}
		\ex(n,F)\ge\max_{i\in[a]}E_i(n)
		=t_d(n)+\max_{i\in[a]}\lambda_i n+O_F(1).
		\end{equation}
	\end{corollary}
	The bound $m_i\ge a+d(l_a-1)$ is a sufficient condition for the
	localization argument in Lemma~\ref{lem:localization}. We do not
	claim it is optimal. %
	In particular, the assertion of
	Theorem~\ref{thm:main} becomes false in general if
	$m_j\ge v(F_0)$ for all $j\in[d-1]$.

	\begin{proposition}\label{prop:smallparts}
		Let $F=S_6\vee K(6,6)$. For arbitrarily large $n$, some graph in
		$\Hcal^*(n,0,4,3)$ contains $F$. 
	\end{proposition}
	\begin{proof}
		Here $a=1$, $d=3$, and $l_1=5$, so 
		the corresponding core size is $0$ and the internal degree bound is $4$. We construct the example when $n$ is a positive
		multiple of $33$. Take three equal classes $V_1,V_2,V_3$, with all
		edges between distinct classes present. We specify $4$-regular
		internal graphs in them.
		
		Let $c$ be the centre of $S_6$ and let $x_1,\ldots,x_5$ be its
		leaves. Place $c,x_1$ in $V_1$ and $x_2,x_3,x_4,x_5$ in $V_2$.
		For the two parts $Q_1,Q_2$ of $K(6,6)$, place all six vertices of
		$Q_1$ in $V_3$, and place three vertices of $Q_2$ in each of $V_1,V_2$.
		The required adjacencies inside $V_1$ are the edge $cx_1$ and the
		six edges between $\{c,x_1\}$ and the three vertices
		$q_1,q_2,q_3$ of $Q_2$ in that class. To complete this to a
		$4$-regular graph on $11$ vertices, add $u_1,\ldots,u_6$ of $V_1$, join
		$q_j$ to $u_{2j-1},u_{2j}$, and add all edges between
		$\{u_1,u_3,u_5\}$ and $\{u_2,u_4,u_6\}$.
		
		Inside $V_2$, the required graph is the $K_{4,3}$ between the four
		leaves and the three vertices of $Q_2$ placed there. Add four new
		vertices, join them one-to-one to the four leaves, and make the new vertices a clique. This is also a $4$-regular graph on $11$
		vertices. Fill $V_1$ and $V_2$ with disjoint copies of their respective
		$11$-vertex graphs, and choose any $4$-regular graph in $V_3$.
		
		For every $|V_i|$, $\phi_4(|V_i|)\le2|V_i|$, and equality holds for
		$|V_i|\ge5$. Consequently the balanced tuple attains the maximum
		in~\eqref{eq:psi}, with value $t_3(n)+2n$. Thus the constructed
		graph belongs to $\Hcal^*(n,0,4,3)$. Every required edge of the
		specified copy of $F$ is either one of the internal edges  or a cross-edge, so that copy is present. Since
		$m_1=m_2=6=v(S_6)$, the conclusion follows.
	\end{proof}

	\section[Proof of the main theorem]{Proof of the main theorem}\label{sec:main-proof}
	\subsection[Stability and the exceptional set]{Stability and the exceptional set}\label{subsec:exceptional}
	
	We use the following standard consequence of the Erd\H{o}s--Simonovits
	stability theorem~\cite{Simonovits3,Furedi}.
	
	\begin{theorem}\label{thm:stability}
		Let $Q$ be fixed with $\chi(Q)=d+1\ge3$. Every 
		$n$-vertex $Q$-free graph with at least $t_d(n)-o(n^2)$ edges admits
		partitions into $d$ classes of sizes $n/d+o(n)$ for which the total
		number of internal edges and the total number of missing edges
		are both $o(n^2)$.
	\end{theorem}
	
	Here an \emph{internal edge} has both endpoints in one class, and a
	\emph{missing edge} is a non-edge whose endpoints lie in
	different classes. The next lemma converts stability into a useful
	minimum-degree estimate. Its proof applies to every fixed
	non-bipartite forbidden graph.
	
	\begin{lemma}\label{lem:extensionvertex}
		Let $Q$ be a graph with $\chi(Q)=d+1\ge3$. Then
		every $n$-vertex extremal $Q$-free graph satisfies
		\begin{equation}\label{eq:minimumdegree}
		\delta(G)\ge\left(1-\frac1d\right)n-o(n).
		\end{equation}
	\end{lemma}
	\begin{proof}
		Let $G$ be an extremal graph of $Q$ on $n$ vertices. Since $G$ is $Q$-free and \(e(G)=\operatorname{ex}(n,Q)\ge t_d(n)\),
		Theorem~\ref{thm:stability} supplies a partition
		$V_1\sqcup\cdots\sqcup V_d$ with almost balanced class sizes and $M=o(n^2)$
		missing edges. Choose $\xi_n\to0$ sufficiently slowly that
		the set $Z$ of vertices having more than $\xi_n n$ missing neighbours
		in some other class has size $o(n)$. Such a choice follows by
		summing missing degrees, whose total is $2M$.
		
		Add a vertex $x$ and join it precisely to $V(G)\setminus(V_1\cup Z)$.
		Its degree is
		\[
		d(x)=n-|V_1|-|Z\setminus V_1|
		=\left(1-\frac1d\right)n-o(n).
		\]
		If the enlarged graph contained $Q$, a copy would have to use $x$.
		Every neighbour of $x$ in that copy lies outside $V_1\cup Z$, and
		hence has at most $\xi_n n$ missing neighbours in $V_1$. There are
		at most $v(Q)$ such neighbours. For large $n$, their common
		neighbourhood in $V_1$ contains a vertex $y$ outside the copy.
		Replacing $x$ by $y$ gives a copy of $Q$ already in $G$, a contradiction.
		This proves~
		\begin{equation}\label{eq:increment}
		\ex(n+1,Q)-\ex(n,Q)\ge\left(1-\frac1d\right)n-o(n).
		\end{equation}
		
		Finally, for any vertex $v\in V(G)$,
		$
		\ex(n,Q)-d_G(v)=e(G-v)\le\ex(n-1,Q).
		$
		Apply~\eqref{eq:increment} at $n-1$ to obtain
		\eqref{eq:minimumdegree}.
	\end{proof}
	
	\begin{lemma}\label{lem:intersection}
		For $c>0$ and an integer $q>0$, there are an integer $M>0$ and
		a constant $c'>0$ such that any  family $A_1,\ldots,A_M$
		of subsets of an $N$-element set, with $|A_j|\ge cN$, contains
		$q$ members whose intersection has size at least $c'N$.
	\end{lemma}
	\begin{proof}
		We may assume that $c\le1$, and let $T_N$ denote the $N$-element set. For $x\in T_N$, let $d(x)$ be
		the number of sets containing $x$. Then $\sum_{x\in T_N}d(x)\ge cMN$.
		The sequence $\binom{k}{q}$, with value zero when $k<q$, is discretely convex: its successive differences are $\binom{k}{q-1}$, which are nondecreasing. Jensen's inequality for its
		piecewise linear interpolation therefore gives
		$
		\sum_{x\in T_N}\binom{d(x)}q\ge N\binom{\lfloor cM\rfloor}q.
		$
		The left side is the sum of the sizes of all $\binom Mq$ intersections of $q$ distinct members of the family.
		Choose $M$ so that $\lfloor cM\rfloor\ge q$. Some intersection then
		has size at least
		$N\binom{\lfloor cM\rfloor}q/\binom Mq$, so we may take $c'=\binom{\lfloor cM\rfloor}q/\binom Mq>0$.
	\end{proof}
	
	\begin{lemma}\label{lem:clean}
		Let  $a\ge 1,d\ge2, l_1\leq \cdots\leq l_{a}$ be positive integers. Let	
		$F_0=\bigsqcup_{j=1}^a S_{l_j+1}$, and let  $F=F_0 \vee K(m_1,\cdots,m_{d-1})$.	  For all sufficiently large $n$, every $n$-vertex extremal $F$-free
		graph $G$ has a partition
		$V(G)=W\sqcup U_1\sqcup\cdots\sqcup U_d$
		with the following properties:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $|W|=O_F(1)$ and $|U_p|=n/d+o(n)$ for every $p\in[d]$;
			\item each $G[U_p]$ is $F_0$-free and $\Delta(G[U_p])\le l_a-1$;
			\item for every $p\in[d]$ and every $v\in U_p$, let $
			\beta_U(v)=\sum_{q\ne p}(|U_q|-d_G(v,U_q))$. Then
			we have $\max_{v\notin W}\beta_U(v)=o(n)$;
			\item the total number of missing edges between distinct $U_p$ is
			$O_F(n)$.
		\end{enumerate}
	\end{lemma}
	\begin{proof}
		Fix $0<\varepsilon<1/(4df)$. Since $\chi(F)=d+1$, $T_d(n)$ is $F$-free and $e(G)\ge t_d(n)$. Theorem~\ref{thm:stability} therefore provides a
		partition with $t_d(n)-o(n^2)$ cross-edges.  Choose a partition
		$V_1\sqcup\cdots\sqcup V_d$ maximizing the number of actual
		cross-edges. Let $I$ be its number of internal edges, $M$ its number
		of missing cross-edges, and $P=\sum_{p<q}|V_p||V_q|\le t_d(n)$.
		It follows that
		$
		|V_p|=n/d+o(n)$, $M=o(n^2)$, $I=o(n^2)$.

		For every $p\in[d]$ and every $v\in V_p$, let $\alpha(v)=d_G(v,V_p)$ and
		$\beta(v)=\sum_{q\ne p}(|V_q|-d_G(v,V_q))$.
		Maximality of the partition gives
		\begin{equation}\label{eq:maxcut}
		d_G(v,V_q)\ge\alpha(v)\qquad(q\ne p),
		\end{equation}
		since moving $v$ to $V_q$ would otherwise increase the cross-edge count.
		
		Let $B_p=\{v\in V_p:\alpha(v)\ge\varepsilon n/2\}$.
		We first claim that $|B_p|=O_F(1)$. If $B_p$ were sufficiently large,
		\eqref{eq:maxcut} and repeated applications of
		Lemma~\ref{lem:intersection} would give distinct
		$c_1,\ldots,c_a\in B_p$ and sets $R_q\subseteq V_q$ satisfying
		\[
		|R_q|\ge\rho n,\qquad
		R_q\subseteq\bigcap_{j=1}^aN_G(c_j)\quad(q\in[d]),
		\]
		where $\rho>0$ depends only on $F$ and $\varepsilon$.
		To justify the repetition, prescribe the required number $a$ of
		surviving vertices after the last class. Working backwards, choose
		the number required before each application of the intersection
		lemma. At each application retain a subfamily of the previously
		retained vertices, so all earlier common neighbourhoods remain valid.
		
		Because $M=o(n^2)$, there is a set $Z$ of $o(n)$ vertices such that
		every vertex outside $Z$ has $o(n)$ missing neighbours. In $R_p\setminus Z$, choose disjoint sets of
		$l_1,\ldots,l_a$ leaves for the centres $c_1,\ldots,c_a$.
		Now select the multipartite factor in the sets $R_q\setminus Z$,
		$q\ne p$, one part at a time. The centres are adjacent to all these
		sets. Every other previously selected vertex excludes only $o(n)$
		choices in a different class. Each required set has size at least
		$\rho n-o(n)$, and the total number of vertices to be selected is
		fixed. Thus all choices can be made, giving $F$, a contradiction.
		This proves the claim.

		Let $W_0=\bigcup_{p\in[d]}B_p$ and $U_p^0=V_p\setminus W_0$.
		For every $v\in U_p^0$,
		$d_G(v)=n-|V_p|+\alpha(v)-\beta(v)
		$
		and~\eqref{eq:minimumdegree} imply
		$\beta(v)\le\alpha(v)+o(n)<\varepsilon n
		$
		for large $n$. If $G[U_p^0]$ contained
		$F_0$, select the multipartite factor successively in the other
		$U_q^0$. Each previously selected vertex has at most $\varepsilon n$
		missing neighbours, and at most $f$ vertices are ever selected.
		At every step at least
		$n/d-o(n)-f\varepsilon n-f>0$ vertices remain. The resulting copy
		of $F$ is impossible, so every $G[U_p^0]$ is $F_0$-free.

		For  each $G[U_p^0]$, take a maximal collection of vertex-disjoint
		copies of $S_{l_a+1}$. There are at most $a-1$ copies, since $a$
		such stars contain $F_0$ after surplus leaves are deleted. Move all
		their vertices into $W_0$. The resulting exceptional set $W$ still
		has bounded size. In each remaining class $U_p$, maximality gives
		$\Delta(G[U_p])\le l_a-1$. This proves (i) and (ii).

		For $v\in U_p$, the bounded internal degree gives $d_G(v)\le l_a-1+|W|+\sum_{q\ne p}|U_q|-\beta_U(v)
		=n-|U_p|+l_a-1-\beta_U(v).$
		Together with~\eqref{eq:minimumdegree}, this yields
		\begin{equation}\label{eq:uniformmissing}
		\beta_U(v)\le n-|U_p|+l_a-1-\delta(G)=o(n)
		\end{equation}
		uniformly over all $p$ and $v\in U_p$. This proves (iii).
		
		Finally, every internal edge
		either meets $W$ or lies in one of the bounded-degree graphs $G[U_p]$.
		Hence $I\le |W|n+\sum_{p=1}^de(G[U_p])\le|W|n+{l_a-1\over2}\sum_{p=1}^d|U_p|=O_F(n)$. Since $e(G)=P-M+I$, $P\le t_d(n)$, and
		$e(G)\ge t_d(n)$, we have $M\le I=O_F(n)$. This proves (iv).
	\end{proof}
	
	\begin{remark}
		The conclusion~\eqref{eq:uniformmissing} is needed when a
		target set has positive but unspecified limiting density. A bound
		of $\varepsilon n$ for one fixed $\varepsilon$ would not suffice:
		the target set could be smaller than $\varepsilon n$.
	\end{remark}
	
	\begin{lemma}\label{lem:greedy}
		Suppose a graph has a partition
		$W\sqcup U_1\sqcup\cdots\sqcup U_d$ with
		$\max_{v\notin W}\beta_U(v)=o(n)$ as in Lemma \ref{lem:clean}.
		Fix $p\in[d]$. Suppose %
		$F_0$ has been embedded with its vertices in $D\cup U_p$, where
		$D\subseteq W$ is the set of its vertices in $W$. For each $q\ne p$,
		let $R_q\subseteq U_q$ have size $\Omega(n)$ and be complete to $D$.
		Then  this copy of $F_0$ extends
		to a copy of $F$,
		choosing its $(d-1)$ multipartite classes from the sets $R_q$.
	\end{lemma}
	\begin{proof}
		Choose a fixed $\rho>0$ such that every $R_q$ has at least $\rho n$
		vertices for large $n$. Select the new parts successively. When choosing a part from $R_q$, require adjacency to all vertices of the embedded $F_0$ and to all previously chosen parts. Adjacency to $D$ holds throughout $R_q$. Every other required vertex lies outside $W$ and in a principal class different from $U_q$, so it excludes only $o(n)$ candidates. There are at most $f$ such vertices. After also excluding the vertices already used, at least $\rho n-f\,o(n)-O_F(1)$ candidates remain. This tends to infinity, so the prescribed part, whose size is fixed, can be selected.
	\end{proof}

	\subsection[Neighbourhood profiles and the linear bound]{Neighbourhood profiles and the linear bound}\label{subsec:profiles}
	
	We now analyse an arbitrary sequence of extremal $F$-free graphs whose
	orders tend to infinity. Apply Lemma~\ref{lem:clean} to each graph.
	After passing to a subsequence, we may assume that $|W|$ is fixed
	and label its vertices consistently. Write $w=|W|$. We use $G,W,U_p$ for the
	members of this sequence, suppressing the sequence index.
	The passage back to all sufficiently
	large orders is given in the final proof of
	Theorem~\ref{thm:main}.
	
	For every $p\in[d]$ and every subset $Y\subseteq W$, define
	\begin{equation}\label{eq:profiles}
	U_{p,Y}=\{u\in U_p:N_G(u)\cap W=Y\}.
	\end{equation}
	Thus each vertex $u\in U_p$ belongs to exactly one class
	$U_{p,Y}$, where $Y=N_G(u)\cap W$. Hence
	$\sum_{Y\subseteq W}|U_{p,Y}|/|U_p|=1$. We say two vertices have the same \emph{profile} if they have exactly
	the same neighbours in $W$. Since $|W|$ is fixed,
	there are at most $2^{|W|}$ profiles in each
	principal class. Passing to a further subsequence,  we may assume
	that all the limits
	$\theta_{p,Y}=\lim_{n\to\infty}\frac{|U_{p,Y}|}{|U_p|}$
	exist. Let $$\Pcal_p=\{Y\subseteq W:\theta_{p,Y}>0\}$$ be the
	set of \emph{positive profiles} in $U_p$. Every positive profile class has size $\Omega(n)$. 
	By definition, $\theta_{p,Y}=0$
	whenever $Y\notin\Pcal_p$. Thus $\sum_{Y\in\Pcal_p}\theta_{p,Y}=1$.
	Since the number of profiles is fixed,
	it follows that
	$|U_p\setminus\bigcup_{Y\in\Pcal_p}U_{p,Y}|=|\bigcup_{Y\notin\Pcal_p}U_{p,Y}|\le 2^{|W|}o(|U_p|)=o(n)$.

	Define
	\begin{equation}\label{eq:rdef}
	r=\max\left\{\left|\bigcap_{p=1}^dY_p\right|:
	Y_p\in\Pcal_p\text{ for all }p\right\}.
	\end{equation}
	
	\begin{lemma}\label{lem:rbound}
		Let $r$ be as in~\eqref{eq:rdef}. Then $r\le a-1$.
	\end{lemma}
	\begin{proof}
		Suppose $r\ge a$ and some tuple of positive profiles has at least $a$ common
		vertices $c_1,\ldots,c_a\in W$. In $U_{1,Y_1}$, choose disjoint
		sets of $l_1,\ldots,l_a$ leaves for these centres. This is possible
		because the profile class has linear size and is complete to all
		the chosen centres. We obtain $F_0$ inside
		$\{c_1,\ldots,c_a\}\cup U_1$. For $q\ne1$, the linear set
		$U_{q,Y_q}$ is also complete to all centres.
		Lemma~\ref{lem:greedy} extends this star forest to $F$, a contradiction.
	\end{proof}
	
	\begin{lemma}\label{lem:residual}
		For every $p\in[d]$, the graph $G[U_p]$ is $F_{a-r}$-free for all
		sufficiently large members of the sequence.
	\end{lemma}
	\begin{proof}
		Choose positive profiles $Y_1,\ldots,Y_d$ for which the intersection
		$C=\bigcap_pY_p$ has size $r$. Suppose that $G[U_p]$ contains
		$F_{a-r}$. Use the $r$ vertices of $C$ as centres of the remaining
		stars, with indices $a-r+1,\ldots,a$. Choose their leaves in
		$U_{p,Y_p}$, avoiding the fixed internal forest and the leaves
		already chosen. This is possible because all centres are adjacent
		to that entire linear set. If $r=0$, there are simply no additional
		stars to choose. We have obtained $F_0$ in $C\cup U_p$.
		Each $U_{q,Y_q}$, $q\ne p$, is linear and complete to $C$.
		Lemma~\ref{lem:greedy} again gives $F$, a contradiction.
	\end{proof}
	
	\begin{lemma}\label{lem:linearbound}
		Along the chosen sequence,
		\begin{equation}\label{eq:linearbound}
		e(G)\le %
		t_d(n)+
		\lambda_{a-r} n+o(n).
		\end{equation}
	\end{lemma}
	\begin{proof}
		For each $p$, choose $Y_p\in\Pcal_p$ randomly with probability
		$\theta_{p,Y_p}$, independently for different $p$. For a fixed
		tuple of profiles and a fixed $z\in W$, we have
		$
		\sum_{p=1}^d\mathbf 1_{\{z\in Y_p\}}
		\le d-1+\mathbf 1_{\{z\in\bigcap_pY_p\}}.
		$
		Indeed, if $z$ is not in all selected profiles, it occurs in at most
		$d-1$ of them. Summing over $z$ and taking expectations gives
		\begin{equation}\label{eq:profileineq}
		\sum_{p=1}^d\mathbb E(|Y_p|)=\sum_{z\in W}\sum_{p=1}^d \mathbb E(1_{\{z\in Y_p\}})
		\le(d-1)w+\mathbb E|\bigcap_{p=1}^dY_p|
		\le(d-1)w+r.
		\end{equation}
		By the definition of the limiting probabilities,
		\begin{align}
		e(W,U_1\cup\cdots\cup U_d)
		&=\sum_{p=1}^d\sum_{Y\subseteq W}|Y|\,|U_{p,Y}|\notag\\&=\frac nd\sum_{p=1}^d\mathbb E|Y_p|+o(n)\le\frac nd\bigl((d-1)w+r\bigr)+o(n).
		\label{eq:Wedges}
		\end{align}
		By Lemmas~\ref{lem:residual} and~\ref{lem:forestbound},
		\begin{equation}\label{eq:internalupper}
		e(G[U_p])\le\frac{l_{a-r}-1}{2}|U_p|+O_F(1)
		\qquad(p\in[d]).
		\end{equation}
		The number of edges with endpoints in different principal classes satisfies
		$
		\sum_{1\le p<q\le d}e_G(U_p,U_q)\le  t_d(n-w)=t_d(n)-\frac{d-1}{d}wn+O_F(1),
		$
		and $e(G[W])=O_F(1)$. Adding these four types of edges and using
		\eqref{eq:Wedges}--\eqref{eq:internalupper} proves the assertion.
	\end{proof}
	
	From now on assume~$\lambda_{i_*}>\lambda_{i'}$ for all $i'\neq i_*$, and write
	$\lambda_* =\lambda_{i_*}$.
	Comparison with~\eqref{eq:linearbound} and \eqref{eq:lower}  yields
	\[  e(G)=t_d(n)+\lambda_*n+o(n),\quad r=a-i_*.\]
	Every upper estimate used in the
	proof of Lemma~\ref{lem:linearbound} must therefore be tight up to
	$o(n)$. We record precisely the consequences needed below.
	
	\begin{lemma}\label{lem:equality}
		For every tuple $Y_p\in\Pcal_p$, $ |\bigcap_{p=1}^dY_p|=a-i_*$.
		For each $z\in W$, at most one principal class has a positive profile
		omitting $z$. In addition, for each $p$,
		\begin{equation}\label{eq:internaldensity}
		e(G[U_p])=\frac{l_{i_*}-1}{2}|U_p|+o(n).
		\end{equation}
	\end{lemma}
	\begin{proof}
		Every tuple from the finite sets $\Pcal_1,\ldots,\Pcal_d$ has
		strictly positive probability under the independent selection above.
		If a tuple had intersection smaller than $a-i_*$, the second inequality
		in~\eqref{eq:profileineq} would lose a fixed positive constant.
		In~\eqref{eq:Wedges}, this would lose a fixed positive multiple of
		$n$, contradicting~\eqref{eq:lower}. This proves
		$|\bigcap_{p=1}^dY_p|=a-i_*$.
		
		For the same reason, the first inequality in~\eqref{eq:profileineq}
		must be an equality. Its pointwise summands are nonnegative.
		Equality therefore holds for every $z\in W$ and every support tuple.
		The pointwise equality cases say that $z$ belongs to all $d$ selected
		profiles or to exactly $d-1$ of them. If two different principal
		classes each had a positive profile omitting $z$, choosing those
		two profiles would violate this condition.
		
		Finally,~\eqref{eq:internalupper} bounds each internal contribution
		by $(l_{i_*}-1)|U_p|/2+O_F(1)$. If one such contribution were smaller by
		a positive multiple of $n$ along a further subsequence, the total
		edge count would again be smaller than~\eqref{eq:lower} by a linear
		amount. This proves~\eqref{eq:internaldensity}.
	\end{proof}
	
	\subsection[The fixed core and completion of the proof]{The fixed core and completion of the proof}\label{subsec:fixed-core}
	
	Fix positive profiles $Y_1^*,\ldots,Y_d^*$ and let
	$C=\bigcap_{p=1}^dY_p^*$, $|C|=a-i_*.
	$
	Although Lemma~\ref{lem:equality} determines the size of every such
	intersection, it does not by itself show that the intersections are
	equal as sets. We next prove this stronger fact.
	
	\begin{lemma}\label{lem:smallforest}
		Assume that $i_*>1$. Then $l_{i_*-1}\le l_{i_*}-1.$
		Moreover, for any fixed integer $t\ge0$, every graph obtained from
		$G[U_p]$ by deleting at most $t$ vertices contains $F_{i_*-1}$,
		for all sufficiently large members of the sequence.
	\end{lemma}
	\begin{proof}
		If $l_{i_*-1}=l_{i_*}$, then
		$\lambda_{i_*-1}=\lambda_{i_*}+1/d$, contrary to the definition of
		$i_*$. Since the leaf numbers are integers and nondecreasing,
		$l_{i_*-1}\le l_{i_*}-1$ follows.
		
		Let $J$ be obtained from $G[U_p]$ by deleting at most $t$ vertices.
		Since $\Delta(G[U_p])\le L$, at most $Lt$ edges are deleted, so
		\eqref{eq:internaldensity} gives
		$e(J)=\frac{l_{i_*}-1}{2}v(J)+o(n).
		$
		If $J$ were $F_{i_*-1}$-free, Lemma~\ref{lem:forestbound} and
		$l_{i_*-1}\le l_{i_*}-1$ would imply
		\[
		e(J)\le\frac{l_{i_*-1}-1}{2}v(J)+O_F(1)
		\le\frac{l_{i_*}-2}{2}v(J)+O_F(1).
		\]
		This contradicts the preceding equality, since $v(J)=n/d+o(n)$.
		This result is uniform over all sets of at most $t$ deleted vertices.
	\end{proof}
	
	\begin{lemma}\label{lem:fixedcore}
		Every vertex of $C$ belongs to every positive profile in every
		principal class. For each $z\in W\setminus C$, there is a unique
		index $p(z)$ such that every positive profile in $U_{p(z)}$ omits
		$z$, while every positive profile in each other principal class
		contains $z$.
	\end{lemma}
	\begin{proof}
		Suppose a positive profile $Y\in\Pcal_p$ omits some $c\in C$.
		Keep $Y_q^*$ fixed for $q\ne p$ and let
		$C'=Y\cap\bigcap_{q\ne p}Y_q^*.
		$ Then $c\notin C'$, and $|C'|=a-i_*$
		by~Lemma \ref{lem:equality}.
		Thus $|C\cup C'|\ge a-i_*+1$. Choose
		$D\subseteq C\cup C'$ with $|D|=a-i_*+1$.
		
		Every vertex of $D$ has a linear neighbourhood in $U_p$. Indeed, a vertex
		of $C$ is complete to $U_{p,Y_p^*}$, and a vertex of $C'$ is complete
		to $U_{p,Y}$. We may choose leaves for one centre at a time, avoiding the
		bounded number of vertices already used. For each $q\ne p$, we also
		have $D\subseteq Y_q^*$, so $D$ is complete to the entire linear set
		$U_{q,Y_q^*}$.
		
		If $i_*=1$, then $|D|=a$. Use these vertices as centres of all stars
		of $F_0$ and select the leaves in their respective linear
		neighbourhoods in $U_p$. Lemma~\ref{lem:greedy}  gives a copy of  $F$, a contradiction.
		
		If $i_*>1$, Lemma~\ref{lem:smallforest} supplies a copy of
		$F_{i_*-1}$ in $G[U_p]$. Use the $a-i_*+1$ vertices of $D$
		as centres of the stars with indices $i_*,\ldots,a$. Choose their
		leaves as above, avoiding the internal copy. We again obtain a copy of $F_0$
		inside $D\cup U_p$, and Lemma~\ref{lem:greedy} gives a copy of $F$.
		This contradiction proves that $C$ is contained in every positive
		profile.
		
		Now let $z\in W\setminus C$. Some fixed profile $Y_p^*$ omits $z$.
		Lemma~\ref{lem:equality} implies that no other principal class has
		a positive profile omitting $z$. Denote this unique possible class
		by $p(z)$. If a positive profile $Y$ in $U_{p(z)}$ contained $z$,
		then $C\cup\{z\}$ would lie in the intersection of $Y$ with any
		positive profiles selected from all other classes. This would give
		an intersection of size at least $a-i_*+1$, contradicting
		Lemma \ref{lem:equality}. Hence every positive profile in
		$U_{p(z)}$ omits $z$, as claimed.
	\end{proof}
	
	The preceding lemma allows us to place the remaining exceptional
	vertices into principal classes. To keep track of the change, retain
	the notation $U_p$ for the classes before this operation. 
	
	\begin{lemma}\label{lem:absorption}For each $p\in[d]$, let
		$
		A_p=\{z\in W\setminus C:p(z)=p\}$ and  $V_p=U_p\cup A_p$.
		Thus
		$V(G)=C\sqcup V_1\sqcup\cdots\sqcup V_d$.
		The new partition  has the following properties:
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $|C|=a-i_*$, $|A_p|=O_F(1)$, and $|V_p|=n/d+o(n)$;
			\item $\Delta(G[V_p\setminus A_p])\le l_a-1$;
			\item every vertex of $C$ is adjacent to all but $o(n)$ vertices
			of each $V_p$;
			\item every $z\in A_p$ has $o(n)$ neighbours in $V_p$ and $o(n)$
			missing neighbours in each $V_q$, $q\ne p$;
			\item every vertex outside $C$ has $o(n)$ missing cross-neighbours
			in the new partition, uniformly over all such vertices;
			\item $e(G[V_p])=(l_{i_*}-1)|V_p|/2+o(n)$ for every $p$.
		\end{enumerate}
	\end{lemma}
	\begin{proof}
		The first two properties follow from Lemma~\ref{lem:clean} and the
		definition of $A_p$. Every positive profile contains $C$, so only
		vertices in the union of the non-positive profiles can miss a given
		vertex of $C$. This union has size $o(n)$ since there are only boundedly many profiles. Adding the $O_F(1)$ vertices of $A_p$ does not affect this estimate. This proves (iii).
		
		For $z\in A_p$, every positive profile of $U_p$ omits $z$, while
		every positive profile of any other $U_q$ contains $z$. Its neighbours
		in $U_p$ and its non-neighbours in $U_q$ are therefore confined to
		unions of non-positive profiles, each of size $o(n)$. This proves
		(iv). For a vertex of a principal class $U_p$, moving the bounded
		set $W\setminus C$ adds at most $O_F(1)$ possible missing
		cross-neighbours. Combine~\eqref{eq:uniformmissing} with (iv) to
		obtain (v). %
		
		Finally, all newly internal edges meet $A_p$. By (iv), their total
		number is $o(n)$. Equation~\eqref{eq:internaldensity} and
		$|V_p|-|U_p|=O_F(1)$ now prove (vi).
	\end{proof}
	
	\begin{remark}
		Property (ii) considers the graph obtained after deleting $A_p$. It does not assert that only boundedly many vertices of
		$G[V_p]$ have internal degree exceeding $L$. Indeed, one  vertex of $A_p$
		can be adjacent to an unbounded, although sublinear, number of
		vertices of $U_p$. %
	\end{remark}

	\begin{lemma}\label{lem:absorbedresidual}
		For every $p\in[d]$, the graph $G[V_p]$ is $F_{i_*}$-free for all
		sufficiently large members of the sequence.
	\end{lemma}
	\begin{proof}
		If $G[V_p]$ contained $F_{i_*}$, use the $a-i_*$ vertices of
		$C$ as centres of the remaining stars. By
		Lemma~\ref{lem:absorption}(iii), each such centre has a linear
		neighbourhood in $V_p$, so the leaves can be selected
		outside the fixed internal forest and all earlier choices. Since $C$ has bounded size,
		for $q\ne p$, the set
		\[
		R_q=\{v\in V_q:v\text{ is adjacent to every vertex of }C\}
		\]
		has size $n/d-o(n)$. When $C$ is
		empty, take $R_q=V_q$. Property (v) of
		Lemma~\ref{lem:absorption} permits us to apply
		Lemma~\ref{lem:greedy} to the new partition, with exceptional set
		$C$. This gives a copy of $F$, a contradiction.
	\end{proof}
	
	\begin{lemma}\label{lem:exactdegree}
		For all sufficiently large members of the sequence and for all $p\in[d]$,
		$\Delta(G[V_p])\le l_{i_*}-1.$
	\end{lemma}
	\begin{proof}
		Suppose some $G[V_p]$ contains a vertex of internal degree at least
		$l_{i_*}$. That vertex and any $l_{i_*}$ of its neighbours form a
		star $S\cong S_{l_{i_*}+1}$. If $i_*=1$, this contradicts
		Lemma~\ref{lem:absorbedresidual} immediately.
		
		Assume $i_*>1$ and let
		$J=G[V_p\setminus(A_p\cup V(S))].$
		By Lemma~\ref{lem:absorption}(ii), $\Delta(J)\le L$. By Lemma~\ref{lem:absorption} (iv),
		deleting $A_p$ removes $o(n)$ internal edges.  After this deletion, the remaining graph has maximum
		degree at most $L$, so deleting the remaining vertices of $S$
		removes at most $L(l_{i_*}+1)=O_F(1)$  edges. Hence
		$e(J)=\frac{l_{i_*}-1}{2}v(J)+o(n)$ and $v(J)=n/d+o(n)$.
		
		If $J$ were $F_{i_*-1}$-free, Lemma~\ref{lem:forestbound} and
		Lemma \ref{lem:smallforest} would give
		\[
		e(J)\le\frac{l_{i_*-1}-1}{2}v(J)+O_F(1)
		\le\frac{l_{i_*}-2}{2}v(J)+O_F(1),
		\]
		a contradiction. Therefore $J$ contains
		$F_{i_*-1}$. This copy is disjoint from $S$, so their union contains
		$F_{i_*}$ in $G[V_p]$, contrary to
		Lemma~\ref{lem:absorbedresidual}.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:main}]
		Corollary~\ref{cor:lower} shows that all graphs in
		$\Hcal^*(n,a-i_*,l_{i_*}-1,d)$ are $F$-free and gives
		$\ex(n,F)\ge E_{i_*}(n)$. Suppose that the asserted description of
		the extremal family fails for arbitrarily large $n$. For each such
		order, there is an extremal graph outside
		$\Hcal^*(n,a-i_*,l_{i_*}-1,d)$. %
		
		Choose a sequence of these counterexamples, with orders tending to
		infinity. Apply Lemma~\ref{lem:clean} and pass to the subsequence
		with convergent profile proportions ($\theta_{p,Y}$) used above. For all sufficiently large graphs of this subsequence,  the profile analysis,
		Lemma~\ref{lem:fixedcore}, and Lemma~\ref{lem:exactdegree} give
		a partition
		\[
		V(G)=C\sqcup V_1\sqcup\cdots\sqcup V_d,
		\qquad |C|=a-i_*,\qquad\Delta(G[V_p])\le l_{i_*}-1.
		\]
		Let $n_p=|V_p|$. Counting separately the edges inside
		$C$, between $C$ and $V(G)\setminus C$, between different principal
		classes, and inside principal classes, we obtain
		\begin{align*}
		e(G)
		&\le\binom{a-i_*}{2}+(a-i_*)(n-a+i_*)
		+\sum_{1\le p<q\le d}n_pn_q+\sum_{p=1}^d\phi_{l_{i_*}-1}(n_p)\\
		&\le\binom{a-i_*}{2}+(a-i_*)(n-a+i_*)
		+\max_{\substack{\boldsymbol n\in\Nzero^d\\\sum_{p\in[d]}n_p=n-a+i_*}}
		\Psi_{l_{i_*}-1}(\boldsymbol n)
		=E_{i_*}(n).
		\end{align*}
		Extremality and the lower bound force equality throughout.
		Equality in the first inequality implies that
		$C$ is a clique, $C$ is complete to $V(G)\setminus C$, all cross-edges
		between principal classes are present, and
		$e(G[V_p])=\phi_{l_{i_*}-1}(n_p)$ for every $p$. Equality in the second
		inequality says
		$(n_1,\ldots,n_d)\in\Bcal(n-a+i_*,l_{i_*}-1,d)$. Together with the internal
		degree bound, these are exactly the conditions in
		Definition~\ref{def:canonical}. Thus $G\in\Hcal^*(n,a-i_*,l_{i_*}-1,d)$,
		contradicting the choice of the sequence.
		
		The extremal family is therefore as asserted for all sufficiently
		large $n$, and its common edge count is $E_{i_*}(n)$.
		The asymptotic formula follows from~\eqref{eq:Easymptotic}.
	\end{proof}
	\begin{proof}[Proof of Corollary~\ref{cor:large-multipartite-factor}]
		Choose a proper $(d-1)$-colouring of $Q$, and let $t\ge M$ be
		at least the size of every colour class. By adding vertices within
		the colour classes and all missing edges between distinct classes,
		we obtain
		\[
		F_0\vee K_{d-1}(M)\subseteq F_0\vee Q
		\subseteq F_0\vee K_{d-1}(t).
		\]
		Theorem~\ref{thm:main} applies to both end graphs, with the same
		maximizing index and the same extremal family. Monotonicity gives
		\[
		E_{i_*}(n)
		=\ex(n,F_0\vee K_{d-1}(M))
		\le\ex(n,F_0\vee Q)
		\le\ex(n,F_0\vee K_{d-1}(t))
		=E_{i_*}(n)
		\]
		for all sufficiently large $n$.
		Every graph in $\Hcal^*(n,a-i_*,l_{i_*}-1,d)$ avoids the smaller
		end graph, and hence avoids $F_0\vee Q$. Conversely, an extremal
		$(F_0\vee Q)$-free graph also avoids the larger end graph and has
		its extremal number of edges. Theorem~\ref{thm:main} therefore
		places it in the same family. 
	\end{proof}	
	
	\noindent\textbf{Use of AI-assisted tools.}
	ChatGPT (OpenAI) was used to assist with  language editing and reference checks.
	The authors are responsible for the mathematical arguments, citations,
	and final manuscript.
	
	\section*{Data availability}
	Data sharing is not applicable to this article as no datasets
	were generated or analysed during the current study.

\end{document}